\documentclass{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{iftex}
\ifPDFTeX
 \usepackage[T1]{fontenc}
 \usepackage{lmodern}
\else
 \usepackage{unicode-math}
\fi
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Relative accuracy of the NPA hierarchy for symmetric doubly tilted CHSH},
  pdfauthor={Kachon Ng},
  pdfsubject={Word length and relative error in semidefinite bounds for Bell inequalities},
  pdfkeywords={NPA hierarchy, doubly tilted CHSH, Bell inequalities,
    quantum correlations, semidefinite programming, noncommutative sums of squares}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\V}{\mathcal V}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}

\title[Relative accuracy for doubly tilted CHSH]{Relative accuracy of the NPA hierarchy\\
  for symmetric doubly tilted CHSH}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}

\begin{document}
\begin{abstract}
We resolve an open question of Pakhunov by proving $a_k\asymp k^{-2}$
for the normalized quadratic coefficient in
the level-$k$ Navascu\'es--Pironio--Ac\'in bound for symmetric doubly
tilted CHSH. For equal tilts $1-t$, let $g(t)$ and $g_k(t)$ denote
the quantum and level-$k$ advantages over the local bound $4-2t$.
We measure levels by total word length. We show that $g_k(t)/(4t^2)$ converges
to $a_k$ as $t\downarrow0$ for each $k\ge2$. Uniformly for $k\ge2$ and
$0<t\le1/100$, we obtain $g_k(t)\asymp t^3+t^2/k^2$ and
$g_k(t)-g(t)=O(t^2/k^2)$. Since $g(t)\sim4t^3/3$, the least level
with $g_k(t)-g(t)\le\eps g(t)$ has order $t^{-1/2}$ for every fixed
$\eps>0$. A Chebyshev majorant gives relative error $O(t)$ at a level
$\pi/(2\sqrt t)+O(1)$.
\end{abstract}
\maketitle

\section{Introduction}

For symmetric doubly tilted CHSH with common tilt $1-t$, the quantum
value exceeds the local bound $4-2t$ by $g(t)=4t^3/3+O(t^4)$ as
$t\downarrow0$ \cite{Chaturvedi,Phase}.
Let $g_k(t)$ be the corresponding excess at level $k$ of the
Navascu\'es--Pironio--Ac\'in (NPA) hierarchy \cite{NPA1,NPA2}.
Pakhunov \cite[Theorem~1.1 and Remark~7.2]{Pakhunov} proved that
$a_k:=\liminf_{t\downarrow0}g_k(t)/(4t^2)>0$ for $k\ge2$,
where the factor $4$ reflects his normalization $s=2t$.
He asked how fast $a_k$ decays as $k\to\infty$
\cite[Section~9.1]{Pakhunov} (see also \cite[Section~8]{Phase}).
We resolve this open question in Corollary~\ref{cor:fixed}.
For every $k\ge2$ the lower limit is a limit, and
\[
 g_k(t)=4a_k t^2+o_k(t^2)\quad(t\downarrow0),\qquad
 a_k\asymp k^{-2},\qquad
 \limsup_{k\to\infty} k^2a_k\le\tfrac38 .
\]

For fixed $k\ge2$ the relative error satisfies
$(g_k(t)-g(t))/g(t)\sim3a_k/t$. This suggests the scale
$k\asymp t^{-1/2}$ but gives no control of the remainder as $k$ grows.
Our uniform estimates establish this order for the least level at
each fixed relative tolerance $\eps>0$.

Let $G=(\Z_2*\Z_2)\times(\Z_2*\Z_2)$ with generating involutions
$A_0,A_1$ in the first factor and $B_0,B_1$ in the second. These are
binary observables in the full group $C^*$-algebra $C^*(G)$.
Observables of different parties commute. Adding equal marginal
tilts to the Clauser--Horne--Shimony--Holt functional \cite{CHSH} gives
\begin{equation}\label{eq:H}
 H_t=A_0(B_0+B_1)+A_1(B_0-B_1)+(1-t)(A_0+B_0),\qquad 0<t<1.
\end{equation}
The local value $\ell(t)=4-2t$ follows from the deterministic CHSH
bound $2$, with equality when all outcomes are $+1$. The quantum
value $q(t)=\max_\omega\omega(H_t)$ over states of $C^*(G)$ is the
commuting-operator value.

Let $W_j$ be the ball of radius $j$ in $G$ for the four generators and
put $\V_j=\operatorname{span}_{\C} W_j$. Length is the \emph{sum} of
the two reduced lengths. For $k\ge1$, the level-$k$ bound is
\begin{equation}\label{eq:sdp}
 q_k(t)=\max_L\left\{L(H_t)\ \middle|\
 L(1)=1,\quad [L(u^{-1}v)]_{u,v\in W_k}\succeq0\right\},
\end{equation}
where $L\colon\V_{2k}\to\C$ is complex linear. Thus
$g(t)=q(t)-\ell(t)$ and $g_k(t)=q_k(t)-\ell(t)$. For $\eps>0$, set
\[
 k_\eps(t)=\min\{k\ge1:q_k(t)-q(t)\le\eps\,g(t)\}.
\]

\begin{theorem}\label{thm:main}
For each fixed $\eps>0$, $k_\eps(t)\asymp_\eps t^{-1/2}$ as
$t\downarrow0$. For a relative tolerance of ten percent,
$k_*(t)=k_{1/10}(t)$ satisfies
\[
 \frac{1}{128\sqrt t}<k_*(t)<\frac{\pi}{2\sqrt t}+5
 \qquad (0<t\le 1/100).
\]
\end{theorem}

The comparison constants in $\asymp$ are absolute unless indicated
by a subscript. Each dihedral factor has two elements of each positive
length, so the matrix in \eqref{eq:sdp} has $|W_k|=1+2k(k+1)$ rows.
Thus $|W_{k_\eps(t)}|\asymp_\eps t^{-1}$.

\subsection{Uniform bounds}
The next estimates explain the exponent in Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:joint}
For $0<t\le1/100$ one has
\begin{equation}\label{eq:joint}
 g_k(t)\asymp t^3+\frac{t^2}{k^2}\quad(k\ge2),\qquad
 \frac43t^3(1-t/2)\le g(t)\le\frac{4t^3}{3(1-8t)} .
\end{equation}
Moreover, for $n(t)$ the least odd integer at least $\pi/(2\sqrt t)$,
\begin{equation}\label{eq:sharp}
 g_k(t)\le\frac{4t^3}{3(1-8t)}
 \qquad\text{whenever } k\ge n(t)+3 .
\end{equation}
\end{theorem}

At $k\asymp t^{-1/2}$ the two terms in \eqref{eq:joint} balance.
The matching cubic coefficients in \eqref{eq:joint} and \eqref{eq:sharp}
give relative error $O(t)$ at $k=n(t)+3$. More generally, the relative
error tends to zero if $k\sqrt t\to\lambda\ge\pi/2$
(Corollary~\ref{cor:transition}). Combining these estimates with a
rounding argument, we prove $q_k(t)-q(t)\le245t^2/k^2$, sharp up to
a constant for $k\sqrt t\le1/200$ (Theorem~\ref{thm:error}).

\subsection{Prior work}
Gigena et al.~\cite[Theorem~1 and Eq.~(18)]{Gigena} determined the
symmetric doubly tilted quantum value by a quartic equation and
studied its NPA bounds numerically. Chaturvedi
\cite[Theorem~1 and Eqs.~(4)--(5)]{Chaturvedi} obtained
$g(t)=4t^3/3+O(t^4)$ and proved that $(q_k(t)-q(t))/g(t)$ tends
to infinity for each fixed $k$. Our $t$ is his $T$.
Pakhunov \cite[Sections~2--3]{Phase} also derived the cubic expansion.
In his computer-assisted lower bound for $g_k(t)$
\cite[Theorem~1.1]{Pakhunov}, both the coefficient of $t^2$ and the
range of validity depend on $k$.

For each fixed $t$, the element $q(t)\one-H_t$ is positive in every
$*$-representation of $\C[G]$, hence a finite sum of Hermitian squares
by Dritschel, Klep, McCullough and Vol\v{c}i\v{c}
\cite[Corollary~4.2]{DKMV}. Taking $k$ at least as large as the word
length of each factor gives $q_k(t)=q(t)$ by \eqref{eq:sdp}.
This proves pointwise exactness without bounding the required level.

\subsection{Idea of the proof}
Evaluating a level-$k$ sum-of-squares certificate on two qubits gives
a vector of trigonometric polynomials. On the diagonal of the angle
plane, we choose a test vector $\xi(x)$ so that the squared norm is
$g_k(t)\|\xi(x)\|^2-4t\sin^4(x/2)+8\sin^6(x/2)$. The same certificate on the
coordinate axes controls the first derivative on the diagonal.
Multiplication by the cube of a normalized Dirichlet kernel preserves
the value and first derivative at zero and bounds the contribution of
$8\sin^6(x/2)$ by $O(k^{-6})$ uniformly in the angle.
A comparison of fourth-order coefficients then gives
$g_k(t)\ge t^2/(10^4 k^2)$ (Section~\ref{sec:lower}).
Appendix~\ref{sec:limit} relates this argument to the two-variable
Motzkin polynomial in \cite{Chaturvedi,Phase}.

For the sharp upper bound, the deficit at the critical tilt controls the
first moment of a central element $\Omega$ on the joint outcome
$A_0=B_0=-1$. To bound the probability of this outcome we majorize
$1$ by $f(w)+w/(6t)$ on $[0,2]$. The resulting estimate depends on
$\sup_{0\le w\le2}\sqrt w\,|f(w)|$. The trial strategy of Section~\ref{sec:setup}
suggests where equality should occur, since $\Omega$ takes the value
$2t$ there. Section~\ref{sec:upper} constructs the majorant and tracks
the word length needed to use it.

\section{Moments and a two-qubit strategy}\label{sec:setup}

\subsection{Finite moment matrices}
The maximum defining $q(t)$ exists by weak-$*$ compactness.
Splitting a shortest word gives $W_{2k}=W_k^{-1}W_k$. The moment
matrix in \eqref{eq:sdp} is positive semidefinite with unit diagonal,
so $L$ is Hermitian and $|L(w)|\le1$ for every $w\in W_{2k}$. Thus
the feasible set is compact. Restriction gives
$q_k(t)\ge q_{k+1}(t)\ge q(t)$. From optimizers at increasing levels
we can extract a subsequence converging on each word. The limit is a
normalized positive definite function on $G$, since every finite
moment matrix is eventually tested. By the GNS construction it defines
a state on $C^*(G)$, proving $q_k(t)\to q(t)$.

As in \cite[Eq.~(3)]{Chaturvedi}, \eqref{eq:sdp} imposes no separate
inequalities on joint outcome probabilities. For $k\ge2$ they follow
automatically, since $(1+a A_i)(1+b B_j)/4$ is a projection in
$\V_2$ for all $a,b\in\{-1,1\}$. The distinction matters at level one.

An element of $\C[G]$ has length at most $j$ if it belongs to $\V_j$.
For a feasible $L$ we use the form and seminorm
\[
 \ip{u}{v}_L=L(u^*v),\qquad \|v\|_L^2=L(v^*v),\qquad u,v\in\V_k.
\]
We compute products in the group algebra before taking the quotient
by the null space. In particular, if $E$ is a projection and
$v,Ev\in\V_k$, then $\|Ev\|_L\le\|v\|_L$, since $Ev$ and $(1-E)v$
are orthogonal. This observation requires no representation of $G$
on the quotient.

We record the dual description of \eqref{eq:sdp}. The proof is
included to specify the degree of the squares, as in
\cite[Proposition~S1 and Lemma~S2]{Chaturvedi}.

\begin{lemma}\label{lem:dual}
For every $k\ge1$ there are finitely many $p_i\in\V_k$ such that
\begin{equation}\label{eq:cert}
 q_k(t)\,\one-H_t=\sum_i p_i^*p_i .
\end{equation}
\end{lemma}

\begin{proof}
The cone of such sums is the image of the positive semidefinite
matrices under
\[
 B\longmapsto\sum_{u,v\in W_k} B_{uv}\,u^{-1}v .
\]
The coefficient at the identity is $\tr B$. The coefficients are
well defined, since applying the left regular representation to the
unit vector at the identity proves linear independence of the group
elements. Thus a convergent sequence of images has lifts with bounded
trace and hence a convergent subsequence of lifts. The cone is closed.

If $q_k(t)\,\one-H_t$ lay outside the cone, separation on the self-adjoint
part of $\V_{2k}$ would give a real linear functional nonnegative on
the cone and strictly negative on this element. Its complex-linear
extension has positive semidefinite moment matrix by testing $p^*p$.
Its value at $1$ must be positive, since a zero diagonal would force
the matrix, and hence the functional, to vanish. Normalizing now
contradicts \eqref{eq:sdp}.
\end{proof}

\subsection{The size of the violation}
Let $Z=\diag(1,-1)$ and let $X$ exchange the two basis vectors.
In the representation $\pi_{x,y}$ on $\C^2\otimes\C^2$, take
\[
 A_0=Z,\quad A_1=\cos x\,Z+\sin x\,X,\qquad
 B_0=Z,\quad B_1=\cos y\,Z+\sin y\,X
\]
on the respective factors. Put $J(x)=(\cos x-1)Z+\sin x\,X$.
The CHSH part of $H_t$ equals $2A_0B_0-(A_1-A_0)(B_1-B_0)$, so
in the basis $00,01,10,11$ we have
\begin{equation}\label{eq:matrix}
 \begin{aligned}
 M_t(x,y)&=\ell(t) I-\pi_{x,y}(H_t)\\
 &=\diag(0,6-2t,6-2t,4-4t)+J(x)\otimes J(y).
 \end{aligned}
\end{equation}

Write $s_x=\sin(x/2)$ and $c_x=\cos(x/2)$, and similarly for $y$.
The quadratic form of $M_t(x,y)$ on $u\ket{00}+v\ket{11}$ is
\begin{equation}\label{eq:compress}
 4|s_xs_y u+c_xc_y v|^2+4(s_x^2+s_y^2-t)|v|^2.
\end{equation}
The trial state below nearly cancels the first square. For the diagonal
test in Section~\ref{sec:lower} we choose a vector that cancels it exactly.

\begin{lemma}\label{lem:trial}
For $0<t\le1/100$, one has $g(t)\ge\frac43t^3(1-t/2)\ge t^3$.
\end{lemma}

\begin{proof}
Set $x=y=2\arcsin\sqrt a$ and $\eta=(1,b,b,-a)^{\mathsf T}$, so
the first square in \eqref{eq:compress} contributes only $4a^4$.
For real $b$, \eqref{eq:matrix} gives
\[
 \begin{aligned}
 \ip{\eta}{M_t(x,x)\eta}={}&4a^4+4(2a-t)a^2
       -16a(1+a)\sqrt{a(1-a)}\,b\\
       &+4(3-t+2a-4a^2)b^2 .
 \end{aligned}
\]
To choose $a$ and $b$, put $b=c\,a^{3/2}/\sqrt{1-a}$. For bounded $c$
the expression becomes, as $a,t\downarrow0$,
\[
 -\tfrac43t^3+\tfrac43(a-t)^2(2a+t)+12(c-\tfrac23)^2a^3
      +O(a^4+ta^3).
\]
The choice $a=t$, $c=2/3$ cancels both squares. Substitution gives
\[
 \ip{\eta}{M_t(x,x)\eta}=-\tfrac43t^3(1-t/3),\qquad
 \|\eta\|^2=1+t^2+\frac{8t^3}{9(1-t)}\le1+2t^2.
\]
Normalize $\eta$ and use $1-t/3\ge(1-t/2)(1+2t^2)$ in the stated range.
\end{proof}

Put $\ell(0)=4$ and let $H_0$ be given by \eqref{eq:H} at $t=0$.
Since
\[
 H_t-\ell(t)\,\one=H_0-\ell(0)\,\one+t(2-A_0-B_0)
\]
and $2-A_0-B_0$ is positive, $g$ is nondecreasing. In particular,
Lemma~\ref{lem:trial} gives $g(t)>0$ throughout $(0,1)$, so
$k_\eps(t)$ is well defined.

\section{A lower bound from the axes and the diagonal}\label{sec:lower}

\begin{proposition}\label{prop:lower}
If $0<t\le1/100$ and $k\ge1$, then
\[
 g_k(t)\ge\frac{t^2}{10^4 k^2}.
\]
\end{proposition}

The obstruction is visible in a fourth Taylor coefficient. For a vector
function $T(x)=\sum_j T_j x^j$, this coefficient in $\|T(x)\|^2$ is
\begin{equation}\label{eq:fourth}
 \|T_2\|^2+2\operatorname{Re}\bigl(\ip{T_0}{T_4}+\ip{T_1}{T_3}\bigr).
\end{equation}
Every term that can be negative contains either $T_0$ or $T_1$.
We shall control these two vectors by the relaxation value, and the
higher derivatives by the word length.

For a real trigonometric polynomial $p$ of degree at most $m\ge1$ we
use the sharp form of Bernstein's inequality
\cite[Eq.~(2.1)]{Totik},
\begin{equation}\label{eq:sharpbern}
 |p'(x)|^2+m^2p(x)^2\le m^2\|p\|_\infty^2 .
\end{equation}
Indeed, if this failed at zero, the sinusoid
$p(0)\cos(mx)+p'(0)\sin(mx)/m$ would have amplitude greater than
$\|p\|_\infty$. Its difference from $p$ alternates sign at the $2m$
extrema of the sinusoid in a period and has a multiple zero at zero.
The interval between successive extrema containing zero therefore has
at least three zeros counted with multiplicity. Each other interval
has at least one. This is impossible, since multiplication by $e^{imx}$
turns the difference into a polynomial of degree at most $2m$ in
$e^{ix}$. Translation gives the result at every $x$.

For a Hilbert-space-valued trigonometric polynomial $F$ of degree at
most $m$, apply \eqref{eq:sharpbern} to the real scalar projection in
the direction of $F'(x)$ when this derivative is nonzero. Iteration
gives the dimension-independent bounds
\begin{equation}\label{eq:bern}
 \|F^{(j)}\|_\infty\le m^j\|F\|_\infty\qquad(j\ge1).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
Assume $k\ge2$. Set $\rho=\sqrt{g_k(t)}$ and take the certificate
of Lemma~\ref{lem:dual}. On the diagonal $x=y$ write $a=\sin^2(x/2)$.
The expression in \eqref{eq:compress} reduces to
\[
 4|au+(1-a)v|^2+4(2a-t)|v|^2.
\]
To cancel the first square, put
\[
 \xi(x)=(1-a,0,0,-a)^{\mathsf T},\qquad
 F(x)=\bigl(\pi_{x,x}(p_i)\xi(x)\bigr)_i .
\]
Evaluating \eqref{eq:cert} gives
\begin{equation}\label{eq:diagonal}
 \|F(x)\|^2=\rho^2\|\xi(x)\|^2+4a^2(2a-t).
\end{equation}
In particular $\|F(0)\|=\rho$, and the last term starts with
$-tx^4/4$.

\smallskip
\noindent\emph{First derivative.}
On the two coordinate axes, the vectors
\[
 \bigl(\pi_{x,0}(p_i)\ket{00}\bigr)_i,\qquad
 \bigl(\pi_{0,x}(p_i)\ket{00}\bigr)_i
\]
both have constant norm $\rho$ by \eqref{eq:matrix} and $J(0)=0$.
Each vector has degree at most $\lceil k/2\rceil$,
since the letters on the varying side alternate. Their derivatives
at zero sum to $F'(0)$ because $\xi'(0)=0$. With $N=2k-1$,
\eqref{eq:bern} yields
\begin{equation}\label{eq:axes}
 \|F'(0)\|\le2\lceil k/2\rceil\rho\le N\rho .
\end{equation}

\smallskip
\noindent\emph{Higher derivatives.}
The positive term $8a^3$ in \eqref{eq:diagonal} vanishes to sixth
order. To use this vanishing in a global derivative bound, multiply
$F$ by the cube of the normalized Dirichlet kernel
\[
 K(x)=\frac1N\sum_{j=-(k-1)}^{k-1}e^{ijx}
     =\frac{\sin(Nx/2)}{N\sin(x/2)} .
\]
The quotient is interpreted by continuity on $2\pi\Z$.
We have $K(0)=1$, $K'(0)=0$, $|K|\le1$ and $\sqrt a\,|K|\le1/N$.
Since $\|\xi(x)\|\le1$, \eqref{eq:diagonal} gives, for $T=K^3F$,
\[
 \|T(x)\|^2\le\rho^2+8\bigl(\sqrt a\,|K(x)|\bigr)^6\le\rho^2+8/N^6,\qquad
 \|T\|_\infty\le M:=\rho+2\sqrt2/N^3 .
\]
The trigonometric degree of $T$ is at most $3(k-1)+k+1=2N$,
since each letter contributes at most one frequency step on the
diagonal. Its Taylor coefficients $T_j=T^{(j)}(0)/j!$ satisfy
$\|T_j\|\le(2N)^jM/j!$. For the first two coefficients we have the
stronger bounds $\|T_0\|=\rho$ and $\|T_1\|\le N\rho$ from
\eqref{eq:axes}.

\smallskip
\noindent\emph{Comparison of coefficients.}
By \eqref{eq:fourth}, the fourth Taylor coefficient at zero satisfies
\[
 [x^4]\|T(x)\|^2
 \ge -2\rho\frac{(2N)^4M}{24}-2N\rho\frac{(2N)^3M}{6}
 =-4\rho N^4 M .
\]
On the other hand, \eqref{eq:diagonal} gives
\[
 [x^4]\|T(x)\|^2=-t/4+\rho^2[x^4]\bigl(K(x)^6\|\xi(x)\|^2\bigr).
\]
Here $K^6\|\xi\|^2$ has degree at most $6(k-1)+2=3N-1$ and
supremum at most one. Thus \eqref{eq:bern} bounds its fourth Taylor
coefficient by $(3N)^4/24$ in modulus. Comparison gives
\[
 \begin{aligned}
 t&\le16\rho N^4M+(3N)^4\rho^2/6\\
  &=\tfrac{59}{2}N^4\rho^2+32\sqrt2\,N\rho
    \le32N^4\rho^2+48N\rho .
 \end{aligned}
\]
If $N^2t\le1$, then $\rho\le t/(50N)$ would imply
$1\le32/2500+48/50<1$. If $N^2t>1$, then
$\rho^2\ge g(t)\ge t^3>t^2/N^2$ by Lemma~\ref{lem:trial}.
In either case $N<2k$ gives the claimed lower bound.

\smallskip
\noindent\emph{Level one.}
Assign $(1,0)$ to $1,A_0,B_0$ and $(1/2,\pm\sqrt3/2)$ to $A_1,B_1$,
respectively. Unit diagonal and symmetry on commuting pairs give all
required word identifications. This Gram matrix has CHSH value $5/2$,
so $g_1(t)\ge1/2$. It gives $L((1-A_1)(1-B_1)/4)=-1/8$, illustrating
the level-one convention in \eqref{eq:sdp}.
\end{proof}

\section{The upper bound from a central polynomial}\label{sec:upper}

For the upper bound we work directly with a feasible moment functional.
A parameter $\tau$ controls the accuracy of the bound and the degree of
the polynomial used to prove it.

\begin{proposition}\label{prop:upper}
Let $n\ge5$ be odd and $k\ge n+3$. If
\[
 0<t\le\tau<1/8,\qquad \sin^2\!\left(\frac{\pi}{2n}\right)\le\tau,
\]
then
\begin{equation}\label{eq:tau}
 g_k(t)\le\frac{4t^2\tau}{3(1-8\tau)}.
\end{equation}
\end{proposition}

\subsection{The deficit at the critical tilt}
Fix a feasible level-$k$ functional $L$ and suppress the subscript
on its form and seminorm. The next two estimates hold for all $k\ge2$.
The projections corresponding to outcome $-1$ are
\[
 P=(1-A_0)/2,\quad R=(1-A_1)/2,\quad
 Q=(1-B_0)/2,\quad S=(1-B_1)/2 .
\]
Set $e=PQ$, $\beta=\|e\|$, $\gamma=\|RS\|$ and $D=4-L(H_0)$.
Expanding \eqref{eq:H} and using commutation between parties gives
\begin{equation}\label{eq:deficit}
 D=2\|P-Q\|^2+
 4\bigl(\|(1-R)Q\|^2+\|P(1-S)\|^2+\gamma^2\bigr).
\end{equation}
For other certificates at the critical tilt, see
\cite[Lemma~3.2]{Pakhunov} and \cite[Theorem~6]{Phase}.
Since $L(P+Q)=2\beta^2+\|P-Q\|^2$, it follows that
\begin{equation}\label{eq:gain}
 L(H_t)-\ell(t)=2tL(P+Q)-D\le4t\beta^2-(1-t)D .
\end{equation}
Thus we need to bound $\beta^2=L(PQ)$, the probability assigned to
the joint outcome $(-1,-1)$ for $A_0,B_0$, in terms of $D$.

For the rest of this section assume the hypotheses of Proposition~\ref{prop:upper}.
The elements
\[
 U=(P-R)^2,\qquad V=(Q-S)^2,\qquad \Omega=U+V
\]
are central. For example $PU=UP=P-PRP$, and the same computation
applies to $R$. In the two-qubit representation,
\[
 \pi_{x,y}(\Omega)=\bigl(\sin^2(x/2)+\sin^2(y/2)\bigr) I.
\]
In particular, $\Omega$ takes the value $2t$ in the strategy of
Lemma~\ref{lem:trial}. For a polynomial $h$ in one variable $w$ of
degree at most $n+1$, define
\[
 \mu(h)=L(eh(\Omega)e).
\]
This is well defined since $2n+6\le2k$. Its zeroth moment is $\beta^2$,
and its first moment satisfies
\begin{equation}\label{eq:moment}
 E:=\mu(w)=\|(1-R)e\|^2+\|(1-S)e\|^2
 \le\tfrac34(D-4\gamma^2).
\end{equation}
For the equality, use $(P-R)e=(1-R)e$ and $(Q-S)e=(1-S)e$.
For the inequality, write $e=Q-(1-P)Q$ in the first norm and
$e=P-P(1-Q)$ in the second. By the contraction property from
Section~\ref{sec:setup},
\[
 \|(1-R)e\|\le\|(1-R)Q\|+\|(1-P)Q\|,\qquad
 \|(1-S)e\|\le\|P(1-S)\|+\|P(1-Q)\|.
\]
Apply $(u+v)^2\le\frac34(4u^2+2v^2)$ to each bound. The identity
$\|(1-P)Q\|^2+\|P(1-Q)\|^2=\|P-Q\|^2$ and \eqref{eq:deficit}
now yield \eqref{eq:moment}.

\subsection{Positivity on an interval}
The moment functional $\mu$ allows us to use scalar inequalities on
$[0,2]$ provided the degrees fit within the word ball.

\begin{lemma}\label{lem:interval}
If $h\in\R[w]$ is nonnegative on $[0,2]$ and $\deg h\le n+1$,
then $\mu(h)\ge0$.
\end{lemma}

\begin{proof}
Write $2d=n+1$. The interval form of the Markov--Luk\'acs theorem gives
\begin{equation}\label{eq:ML}
 h(w)=\sum_j h_j(w)^2+w(2-w)\sum_j b_j(w)^2,\qquad
 \deg h_j\le d,\quad\deg b_j\le d-1 .
\end{equation}
To see this directly, $(1+z^2)^{2d}h(2z^2/(1+z^2))$ is nonnegative
on the real line. It is the squared modulus of a polynomial of degree
at most $2d$, by pairing conjugate roots and halving the multiplicities
of real roots. The zero polynomial is immediate. Averaging at $z$ and
$-z$ separates the even and odd parts and gives
$|A(z^2)|^2+\nobreak z^2|B(z^2)|^2$ with $\deg A\le d$, $\deg B\le d-1$.
Substitution of $r=z^2=w/(2-w)$ yields
\[
 2^{2d}h(w)=|(2-w)^d A(r)|^2+
             w(2-w)|(2-w)^{d-1}B(r)|^2 .
\]
The expressions inside the absolute values are polynomials in $w$,
so the identity extends to $w=2$. Taking real and imaginary parts
gives \eqref{eq:ML}.

Both $\Omega=\sum_i X_i^2$ and $2-\Omega=\sum_j Y_j^2$ have
self-adjoint factors of length one, since $1-U=(1-P-R)^2$ and
$1-V=(1-Q-S)^2$. Centrality gives
\[
 \Omega(2-\Omega)=\sum_{i,j}(Y_jX_i)^*(Y_jX_i).
\]
Applying $\mu$ to \eqref{eq:ML} therefore gives a sum of squared
seminorms of $h_j(\Omega)e$ and $Y_jX_i b_r(\Omega)e$.
All these vectors have length at most $2d+2=n+3\le k$.
\end{proof}

\subsection{A Chebyshev majorant}
We shall estimate $\beta^2=\mu(1)$ by finding a polynomial $f$ of
degree at most $(n-1)/2$ with $1\le f(w)+\alpha w$ on $[0,2]$.
This gives $\beta^2\le\mu(f)+\alpha E$. To see which norm of $f$
matters, put $z=f(\Omega)e$. In estimating $\mu(f)=\ip{1}{z}$ the
crucial term will be
\begin{equation}\label{eq:target}
 \|(1-R)(1-S)z\|^2
 \le\tfrac14\mu(w^2f^2)
 \le\tfrac E4 M_f,\qquad M_f=\sup_{0\le u\le2}u f(u)^2.
\end{equation}
We verify \eqref{eq:target} in the proof of Proposition~\ref{prop:upper}.

For $\alpha>0$ the function $\sqrt w(1-\alpha w)$ on $w\ge0$
attains its maximum at $w=1/(3\alpha)$. We place this maximum at
$2\tau$, the value of $\Omega$ in the trial strategy when $\tau=t$.
This gives $\alpha=1/(6\tau)$, so every such majorant satisfies
\[
 \sup_{0\le w\le2}\sqrt w\,|f(w)|
 \ge\max_{0\le w\le2}\sqrt w\bigl(1-w/(6\tau)\bigr)
 =\frac{2\sqrt{2\tau}}{3}.
\]
The next lemma realizes this lower bound. The choice of contact point
will also be reflected in Corollary~\ref{cor:transition}, where the
leading bound on $g_k(t)/g(t)$ is minimized at $\tau/t=1$.

\begin{lemma}\label{lem:cheb}
Under the hypotheses of Proposition~\ref{prop:upper}, there is a real
polynomial $f$ of degree at most $(n-1)/2$ such that, for $0\le w\le2$,
\begin{equation}\label{eq:poly}
 f(w)\ge1-\frac{w}{6\tau},\qquad
 |f(w)|\le\frac{2}{\sqrt3},\qquad
 \sqrt w\,|f(w)|\le\frac{2\sqrt{2\tau}}3 .
\end{equation}
\end{lemma}

\begin{proof}
Put $x=\sqrt{w/(2\tau)}$. We seek an odd polynomial
$p_n(x)=3xf(2\tau x^2)/2$ that is bounded by one in modulus and lies
above $(3x-x^3)/2$ for $0\le x\le1/\sqrt{\tau}$. These conditions
force $p_n(1)=1$. Up to sign, $\sin(n\arcsin u)$ is the Chebyshev
polynomial of the first kind. We rescale it so that the first positive
maximum occurs at $x=1$. Set
\[
 \vartheta=\frac{\pi}{2n},\qquad
 p_n(x)=\sin\bigl(n\arcsin(x\sin\vartheta)\bigr),\qquad
 f(w)=\frac{2p_n(x)}{3x}.
\]
Here $x\sin\vartheta\le1$. Since $n$ is odd, the multiple-angle formula
gives an odd polynomial of degree at most $n$ in $x$. Thus $f$ is a
polynomial in $w$ of the required degree, with $f(0)=2n\sin\vartheta/3$.
The bound $|\sin(nu)|\le\min(1,n|\sin u|)$ gives the last two
inequalities of \eqref{eq:poly}, since $2n\sin\vartheta/3\le\pi/3<2/\sqrt3$.

It remains to prove $p_n(x)\ge(3x-x^3)/2$. For $x\ge2$ the right
side is at most $-1$. For $0\le x<2$ define
$\phi(v)=\arcsin(x\sin v)$ on $[0,\pi/6]$. As $\phi(0)=0$ and
\[
 \phi''(v)=\frac{x(x^2-1)\sin v}{(1-x^2\sin^2 v)^{3/2}},
\]
the quotient $\phi(v)/v$ is nonincreasing for $x\le1$ and
nondecreasing for $x\ge1$. Comparing its values at $\vartheta$ and
$\pi/6$, and comparing $\phi(\vartheta)$ with $\vartheta$, we find that
$n\phi(\vartheta)$ lies between $3\phi(\pi/6)$ and $\pi/2$ in either case.
The sine increases on $[0,\pi/2]$ and decreases on $[\pi/2,3\pi/2]$.
Consequently
\[
 p_n(x)\ge\sin\bigl(3\arcsin(x/2)\bigr)=(3x-x^3)/2 .
\]
Division by $3x/2$ and continuity at zero complete the proof.
\end{proof}

\subsection{Completing the upper bound}
\begin{proof}[Proof of Proposition~\ref{prop:upper}]
Let $f$ be as in Lemma~\ref{lem:cheb} and put $z=f(\Omega)e$.
Its length is at most $n+1$. Centrality gives $Pz=Qz=z$ and
$\ip{1}{z}=\mu(f)$. By Lemma~\ref{lem:interval} and \eqref{eq:poly},
\begin{align}
 \beta^2&\le E/(6\tau)+\ip{1}{z},\qquad
 \|z\|^2\le\tfrac43\beta^2, \label{eq:mass}\\
 \|(1-R)z\|^2+\|(1-S)z\|^2&=\mu(wf^2)\le\tfrac43 E .
 \label{eq:single}
\end{align}
For the product of the two complementary projections, commutation
between parties gives
\[
 (P-R)(Q-S)z=(P-R)(1-S)z=(1-S)(1-R)z .
\]
Now $\Omega^2-4UV=(U-V)^2$ and $(U-V)z\in\V_{n+3}$, which proves
the first inequality in \eqref{eq:target}. The second follows by
applying Lemma~\ref{lem:interval} to
$w(M_f-wf(w)^2)$. Since $M_f=8\tau/9$, we obtain
\begin{equation}\label{eq:mixed}
 \begin{aligned}
 \|(1-R)(1-S)z\|^2
 &=L\bigl(eUV f(\Omega)^2 e\bigr)\\
 &\le\tfrac14\mu(w^2f^2)\le \tfrac{2\tau}{9} E
 \le\tfrac{\tau D}{6}.
 \end{aligned}
\end{equation}
In \eqref{eq:mass}--\eqref{eq:mixed} the four polynomials tested for
positivity are
\[
 f-1+w/(6\tau),\quad 4/3-f^2,\quad w(4/3-f^2),\quad
 w(8\tau/9-wf^2).
\]
Their degrees are at most $(n-1)/2,n-1,n,n+1$, respectively.

To bound $\ip{1}{z}$, expand
\[
 1=RS+(1-R)+(1-S)-(1-R)(1-S).
\]
The $RS$ term contributes at most $2\gamma\beta/\sqrt3$ by
\eqref{eq:mass}. The middle two terms give
\[
 \ip{(1-R)Q}{(1-R)z}+\ip{P(1-S)}{(1-S)z},
\]
since $Pz=Qz=z$. By \eqref{eq:deficit}, \eqref{eq:single} and
\eqref{eq:moment}, their sum has modulus at most
$\frac12\sqrt D\sqrt{4E/3}\le D/2$. For the last term, move both
projections onto $z$ and use \eqref{eq:mixed}. We have proved
\begin{equation}\label{eq:muf}
 \mu(f)\le\frac{2\gamma\beta}{\sqrt3}+\frac D2+\sqrt{\frac{\tau D}{6}} .
\end{equation}
Combining this with \eqref{eq:mass} and \eqref{eq:moment} gives
\[
 \beta^2\le\frac{D}{8\tau}-\frac{\gamma^2}{2\tau}
       +\frac{2\gamma\beta}{\sqrt3}+\frac D2+\sqrt{\frac{\tau D}{6}} .
\]
Completing the square in $\gamma$ bounds the two terms involving
$\gamma$ by $2\tau\beta^2/3$. Set $b=1-2\tau/3$. Substitution in
\eqref{eq:gain} yields
\[
 b\bigl(L(H_t)-\ell(t)\bigr)
 \le-\frac{A}{2} D+4t\sqrt{\frac{\tau D}{6}},
 \qquad A=2b(1-t)-t/\tau-4t.
\]
Since $t\le\tau$, we have $A\ge1-22\tau/3$ and
$bA\ge(1-2\tau/3)(1-22\tau/3)\ge1-8\tau>0$.
Maximizing the quadratic in $\sqrt D$ gives
\begin{equation}\label{eq:refined}
 L(H_t)-\ell(t)\le
 \frac{4t^2\tau}{3b[2b(1-t)-t/\tau-4t]}
 \le\frac{4t^2\tau}{3(1-8\tau)} .
\end{equation}
Taking the maximum over $L$ proves \eqref{eq:tau}.
\end{proof}

\subsection{The degree of the majorant}
Let $0<\tau<1/8$ and let $d$ be a nonnegative integer. There exists a
real polynomial of degree at most $d$ satisfying \eqref{eq:poly} if and only if
\[
 (2d+1)\arcsin\sqrt\tau\ge\pi/2 .
\]
Indeed, for any such $f$ the trigonometric polynomial
\[
 p(\theta)=\frac{3\sin\theta}{2\sqrt\tau}\,f(2\sin^2\theta)
\]
has degree at most $2d+1$, satisfies $\|p\|_\infty\le1$, and takes
the values $0$ and $1$ at $0$ and $\arcsin\sqrt\tau$, respectively.
For $0<r<1$, \eqref{eq:sharpbern} implies
$|(\arcsin(rp))'|\le2d+1$. Integration between these points followed
by $r\uparrow1$ proves necessity. Conversely the degree condition
implies $2d+1\ge5$, so the construction above applies with $n=2d+1$.
This optimality concerns the scalar inequalities \eqref{eq:poly}
alone. Other certificates could require a smaller NPA level.

\section{The relative accuracy threshold}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Let $0<t\le1/100$. Since $\sin^2(\pi/(2n(t)))\le t$, we may
take $\tau=t$ and $n=n(t)$ in Proposition~\ref{prop:upper}. Together
with Lemma~\ref{lem:trial} this proves \eqref{eq:sharp} and the bounds
on $g(t)$ in \eqref{eq:joint}. In particular, we recover
$g(t)=4t^3/3+O(t^4)$ directly in $C^*(G)$.

The lower bound for $g_k(t)$ in \eqref{eq:joint} follows from $g_k(t)\ge g(t)$,
Lemma~\ref{lem:trial} and Proposition~\ref{prop:lower}. For the upper
bound with $k\ge8$, take $n_k$ to be the largest odd integer at most
$k-3$. Then $n_k\ge5$, $n_k\ge k/2$ and
\begin{equation}\label{eq:sk}
 \tau_k:=\sin^2\!\left(\frac{\pi}{2n_k}\right)
 \le\min\{1/10,\pi^2/k^2\}.
\end{equation}
Taking $\tau=\max\{t,\tau_k\}$ in Proposition~\ref{prop:upper} gives
\[
 g_k(t)\le\tfrac{20}{3} t^2\max\{t,\tau_k\}
 \le\tfrac{20}{3}\bigl(t^3+\pi^2t^2/k^2\bigr).
\]

For the remaining levels we use a bound valid for every $k\ge2$.
In the notation of \eqref{eq:deficit}, we have the decomposition
\[
 L(P)=\ip{1}{P(1-S)}+\ip{S}{P-Q}+\ip{S}{(1-R)Q}+\ip{RS}{Q}.
\]
Since $\|S\|,\|Q\|\le1$, weighted Cauchy--Schwarz gives
$L(P)\le\sqrt{5D}/2$ by \eqref{eq:deficit}, with
$5/4=1/4+1/2+1/4+1/4$.

Exchanging the two parties gives the same bound for $L(Q)$. By \eqref{eq:gain},
\postdisplaypenalty=10000
\begin{equation}\label{eq:crude}
 L(H_t)-\ell(t)\le2t\sqrt{5D}-D\le5t^2 .
\end{equation}
This suffices for $2\le k<8$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $0<t\le1/100$. If $g_k(t)\le(1+\eps)g(t)$, then
Proposition~\ref{prop:lower} and \eqref{eq:joint} give
\[
 (k\sqrt t)^2\ge\frac{3(1-8t)}{40000(1+\eps)} .
\]
For $\eps=1/10$ the right side is at least
$69/1{,}100{,}000>1/128^2$. Conversely, at $k=n(t)+3$,
\eqref{eq:joint} and \eqref{eq:sharp} give
\[
 \frac{g_k(t)}{g(t)}
 \le\frac{1}{(1-8t)(1-t/2)}\le\frac{5000}{4577}<\frac{11}{10}.
\]
Since $n(t)+3<\pi/(2\sqrt t)+5$, this proves the explicit estimate.
As $[(1-8t)(1-t/2)]^{-1}\to1$, the same level suffices for every
fixed $\eps>0$ once $t$ is sufficiently small.
\end{proof}

Keeping the first bound in \eqref{eq:refined} yields a more precise
upper bound on the relative error when $k\sqrt t$ has a finite positive limit.

\begin{corollary}\label{cor:transition}
Suppose $t\downarrow0$ and $k\sqrt t\to\lambda\in(0,\infty)$. Set
$c=\max\{1,\pi^2/(4\lambda^2)\}$. Then
\[
 \limsup\frac{q_k(t)-q(t)}{g(t)}
 \le\frac{(c-1)^2}{2c-1}.
\]
In particular, the relative error tends to zero if $\lambda\ge\pi/2$.
For every fixed $\eps>0$,
\[
 \limsup_{t\downarrow0}\sqrt t\,k_\eps(t)
 \le \frac{\pi}{2\sqrt{1+\eps+\sqrt{\eps(1+\eps)}}}.
\]
\end{corollary}

\begin{proof}
Since $n_k=k+O(1)$ in \eqref{eq:sk}, we have $k^2\tau_k\to\pi^2/4$.
Take $\tau=\max\{t,\tau_k\}$, so $\tau/t\to c$ and $b=1-2\tau/3\to1$.
Divide \eqref{eq:refined} for an optimizer by $g(t)\sim4t^3/3$.
This gives
\[
 \limsup \frac{g_k(t)}{g(t)}\le\frac{c^2}{2c-1}
 =1+\frac{(c-1)^2}{2c-1},
\]
proving the first claim. For the second, let $c_\eps=1+\eps+\sqrt{\eps(1+\eps)}$.
The function $(c-1)^2/(2c-1)$ is strictly increasing for $c\ge1$
and equals $\eps$ at $c_\eps$. Thus $k=\lceil\lambda/\sqrt t\rceil$
suffices for small $t$ whenever $\lambda>\pi/(2\sqrt{c_\eps})$.
Let $\lambda$ decrease to this endpoint.
\end{proof}

\section{The relaxation error and the fixed-level coefficient}\label{sec:round}

For $k\ge n(t)+3$, \eqref{eq:joint} and \eqref{eq:sharp} give
$q_k(t)-q(t)=O(t^4)$. This estimate is independent of $k$. We now
round feasible moment matrices to finite-dimensional tensor-product
strategies and obtain an error bound that tends to zero with $k$ for
fixed $t$.

\begin{theorem}\label{thm:error}
For $0<t\le1/100$ and $k\ge2$,
\[
 0\le q_k(t)-q(t)\le245\,\frac{t^2}{k^2}.
\]
If in addition $k\sqrt t\le1/200$, then
$q_k(t)-q(t)\ge t^2/(16000 k^2)$.
\end{theorem}

\subsection{Rounding along a path}
The rounding preserves the marginals of $A_0,B_0,B_1$ and both
correlations involving $A_0$.
The rounded $A_1$ moments are convex combinations of the prescribed
moments and those of the constant outcome $+1$, with weight $O(k^{-2})$
on the latter. For an optimizer the cost of this change is controlled
by the slope of its advantage as a function of $t$. When $\tau_k\le2t$,
testing the same functional at $2t$ bounds this slope by $O(t^2)$.

\begin{lemma}\label{lem:path}
Let $k\ge3$ and let $L$ be feasible in \eqref{eq:sdp}. There are a
state $\omega$ arising from a finite-dimensional tensor-product
representation and a number $\delta\in[0,1)$ with
$\delta\le\pi^2/k^2$ such that for $c\in\{1,B_0,B_1\}$,
\[
 \omega(c)=L(c),\quad
 \omega(A_0c)=L(A_0c),\quad
 \omega(A_1c)=(1-\delta)L(A_1c)+\delta L(c).
\]
\end{lemma}

\begin{proof}
The Cayley graph of the first dihedral factor under right multiplication
is a line with alternating edge labels. Put $m=k-1$. The ball of
radius $m$ has $2m$ edges, with different labels at its two ends.
Remove the endpoint incident to the $A_1$ edge. The remaining vertices
form a path $\mathcal X$ of $m$ consecutive $A_0$ pairs, joined by
$A_1$ edges. On both vertices of pair $j$ set
\[
 f_x=\lambda_j=k^{-1/2}\sin(\pi j/k),\qquad 1\le j\le m .
\]
Then $\sum_{x\in\mathcal X} f_x^2=2\sum_{j=1}^m \lambda_j^2=1$.

Let $v_w$ denote the moment vectors, with
$\ip{v_u}{v_w}=L(u^{-1}w)$. For each $b\in\{0,1\}$, the vectors
$v_{xB_b^e}$ with $x\in\mathcal X$, $e\in\{0,1\}$ have indices in
$W_k$. The Gram entry for $(x,e)$ and $(y,d)$ is
$L(x^{-1}y B_b^{e+d})$, unchanged when both exponents $e,d$ are
replaced by $1-e,1-d$. This permutation of the indices therefore
preserves every linear relation among the vectors and defines an
involutive isometry on their span. Extend it by the identity on the
orthogonal complement to obtain a reflection $T_b$. We can make the two
extensions independently.

On the tensor product of $\ell^2(\mathcal X)$ and the moment space, take
the unit vector $\Psi=\sum_{x\in\mathcal X} f_x\ket{x}\otimes v_x$.
Write $T(1)=I$, $T(B_b)=T_b$. For any matrix $M$ on the first factor,
\begin{equation}\label{eq:rounded}
 \ip{\Psi}{(M\otimes T(c))\Psi}
  =\sum_{x,y\in\mathcal X} f_x f_y M_{xy} L(x^{-1}y c).
\end{equation}
Taking $M=I$ gives $L(c)$. Swapping the vertices of each $A_0$ pair
gives $L(A_0c)$.

For $A_1$ take the identity on the two unmatched endpoints and the
reflection $2uu^{\mathsf T}/(u^{\mathsf T}u)-I$ on each internal
$A_1$ edge $\{x,y\}$, where $u=(f_x,f_y)^{\mathsf T}$. In
\eqref{eq:rounded} the diagonal entries of this block contribute
$(f_x^2-f_y^2)^2/(f_x^2+f_y^2)$ times $L(c)$, and the off-diagonal
entries contribute $4f_x^2f_y^2/(f_x^2+f_y^2)$ times $L(A_1c)$.
The weights add to $f_x^2+f_y^2$. These reflections on separate
tensor factors define a representation of $G$. The vector state of
$\Psi$ has the claimed moments for
\[
 \delta=\lambda_1^2+\lambda_m^2+
 \sum_{j=1}^{m-1}\frac{(\lambda_j^2-\lambda_{j+1}^2)^2}{\lambda_j^2+\lambda_{j+1}^2}.
\]
Each internal edge contributes a strictly positive weight to $L(A_1c)$,
so $\delta<1$. Set $\lambda_0=\lambda_k=0$. Using $(a+b)^2\le2(a^2+b^2)$ and the identity
$\lambda_{j-1}+\lambda_{j+1}=2\cos(\pi/k)\lambda_j$ gives
\[
 \delta\le2\sum_{j=0}^{k-1}(\lambda_{j+1}-\lambda_j)^2
 =2(1-\cos(\pi/k))\le\pi^2/k^2 .\qedhere
\]
\end{proof}

As a consequence, $q(t)$ also equals the supremum over
finite-dimensional tensor-product strategies. Indeed,
$|L(H_t)-\omega(H_t)|\le4\delta$ by the moment identities and
$|L(w)|\le1$. Apply Lemma~\ref{lem:path} to the restrictions of a
maximizing state on $C^*(G)$ and let $k\to\infty$.

\begin{proof}[Proof of Theorem~\ref{thm:error}]
For $2\le k\le7$, \eqref{eq:crude} gives the upper bound since
$5k^2\le245$. Let $k\ge8$ and use $\tau_k$ from \eqref{eq:sk}.
If $2t<\tau_k$, apply Proposition~\ref{prop:upper} with $\tau=\tau_k$ to get
\[
 q_k(t)-q(t)\le g_k(t)\le\tfrac{20}{3}t^2 \tau_k
 \le \frac{20\pi^2}{3}\frac{t^2}{k^2}.
\]

Suppose $\tau_k\le2t$. Average an optimizer $L$ under exchange of
the parties, so $L(P)=L(Q)$. Put $\sigma=L(2-A_0-B_0)=4L(Q)$.
By Lemma~\ref{lem:path},
\[
 \begin{aligned}
 q_k(t)-q(t)&\le L(H_t)-\omega(H_t)\\
 &=\delta L((A_1-1)(B_0-B_1))=4\delta L(RQ-RS)
 \le\delta\sigma .
 \end{aligned}
\]
Indeed $(1-R)Q$ and $RS$ are projections in $\V_2$ and have nonnegative
moments. To estimate $\sigma$, test the same $L$ at $2t$. Since the
advantage of $L$ is affine in the parameter with slope $\sigma$,
\[
 t\sigma\le g_k(2t)-g_k(t)\le g_k(2t)
 \le\frac{32t^3}{3(1-16t)}
\]
by Proposition~\ref{prop:upper} with $\tau=2t$.
This proves the upper bound, since $32\pi^2/(3(1-16t))<126$.

Finally, if $k\sqrt t\le1/200$, then \eqref{eq:joint} gives
$g(t)\le3t^3/2$, so Proposition~\ref{prop:lower} yields
\[
 q_k(t)-q(t)\ge \frac{t^2}{10^4 k^2}-\frac32t^3
 \ge \frac{t^2}{16000 k^2} .\qedhere
\]
\end{proof}

\subsection{Quadratic growth at a fixed level}
Pakhunov \cite[Sections~1.1 and~2.1]{Pakhunov} uses the parameter
$s=2t$ and writes $c_k(s)$ for the level bound. In this notation
$c_k(2t)=q_k(t)$. Indeed, the word length is the same, and averaging
the moment matrix with its complex conjugate and then under exchange
of the parties preserves feasibility and the score. For real moments
$L(w^{-1})=\overline{L(w)}=L(w)$. The coefficient in
\cite[Remark~7.2]{Pakhunov} is defined by a lower limit. We can now
answer the question about its decay in \cite[Section~9.1]{Pakhunov}.

\begin{corollary}\label{cor:fixed}
For every $k\ge2$ the limit
\[
 a_k=\lim_{s\downarrow0}\frac{c_k(s)-4+s}{s^2}
\]
exists. One has $a_k\asymp k^{-2}$ and
$\limsup_{k\to\infty} k^2 a_k\le3/8$.
At fixed $k\ge2$,
\[
 q_k(t)-q(t)=4a_k t^2+o(t^2),\qquad
 \lim_{t\downarrow0}t\,\frac{q_k(t)-q(t)}{g(t)}=3a_k .
\]
\end{corollary}

\begin{proof}
For fixed $k$ and $r\in\R$, the set
$\{t\in(0,1):g_k(t)>rt^2\}$ is semialgebraic. Indeed, it is the
projection of the constraints in \eqref{eq:sdp} together with
$L(H_t)-\ell(t)>rt^2$. These are polynomial conditions in $t$ and the
real and imaginary parts of the moments, since positive
semidefiniteness is characterized by Hermitian symmetry and
nonnegative principal minors. The assertion follows by the
Tarski--Seidenberg theorem \cite[Chapter~2]{BCR}. A semialgebraic
subset of the line is a finite union of intervals and points, so
membership is constant sufficiently close to zero from the right.
No $r$ can therefore lie strictly between the lower and upper limits
of $g_k(t)/t^2$. The uniform estimates in \eqref{eq:joint} give a
finite limit comparable to $k^{-2}$. It equals $4a_k$ by the change of
variable $s=2t$. The fixed-level asymptotics now follow from
$g(t)=4t^3/3+O(t^4)$.

For the upper limit, fix $k\ge8$ and choose an optimizer $L$ at $t$.
By \eqref{eq:crude}, $0\le g_k(t)\le2t\sqrt{5D}-D$, so $D\le20t^2$.
Then $\gamma=O(t)$ by \eqref{eq:deficit}, and the estimate preceding
\eqref{eq:crude} gives $\beta^2\le L(P)\le\sqrt{5D}/2=O(t)$.

Take the explicit polynomial from Lemma~\ref{lem:cheb} with
$n=n_k$ and $\tau=\tau_k$ from \eqref{eq:sk}, for $t\le\tau_k$.
At fixed $k$ we can use its value at zero,
$f(0)=2n_k\sqrt{\tau_k}/3$. Indeed, Lemma~\ref{lem:interval}
applied to $f(w)-f(0)+\|f'\|_{\infty,[0,2]}w$, followed by
\eqref{eq:muf} and \eqref{eq:moment}, gives
\[
 f(0)\beta^2
 \le\mu(f)+\|f'\|_{\infty,[0,2]} E
 \le\sqrt{\tau_k D/6}+O_k(t^{3/2}).
\]
Consequently \eqref{eq:gain} yields
\[
 g_k(t)\le\frac{\sqrt6}{n_k}t\sqrt D-D+O_k(t^{5/2})
 \le\frac{3t^2}{2n_k^2}+O_k(t^{5/2}).
\]
Divide by $4t^2$ and let $t\downarrow0$ to get $a_k\le3/(8n_k^2)$.
As $n_k/k\to1$, this proves the bound on the upper limit.
\end{proof}

The estimates leave open whether $\sqrt t\,k_\eps(t)$ has a limit
for each $\eps>0$. The least level giving exact equality $q_k(t)=q(t)$
is at least a constant times $t^{-1/2}$. We do not know whether it
also admits an upper bound of this order.

\appendix
\section{A two-variable limit of sum-of-squares certificates}\label{sec:limit}

Proposition~\ref{prop:lower} already implies that $g_k(t)/t^3\to\infty$
when $k\sqrt t\to0$. We give an independent proof of this implication
using the two-angle test of Chaturvedi
\cite[Eqs.~(6)--(10) and Lemma~S6]{Chaturvedi}. As the level grows,
so do the list of words and the possible number of squares. We
estimate the Taylor remainder in Hilbert space norm and take limits
only in a fixed space of Gram matrices.

\begin{lemma}\label{lem:limit}
Suppose $h_j>0$ with $h_j\downarrow0$, and let $F_j$ be finite sums of the form
\[
 F_j(z)=\sum_\lambda p_{j,\lambda}(z)e^{i\lambda\cdot z},
 \qquad z\in\R^2,\quad \lambda\in[-h_j,h_j]^2,
\]
where the $p_{j,\lambda}$ are polynomials of degree at most three
with values in a complex Hilbert space that may depend on $j$.
If $\|F_j(z)\|\le C(1+|z|)^3$ uniformly in $j,z$ and
$\|F_j(z)\|^2\to p(z)$ pointwise, then $p$ is a sum of at most ten squares of
real polynomials of total degree at most three.
\end{lemma}

\begin{proof}
Choose a Schwartz function $\phi$ whose Fourier transform is smooth,
compactly supported and equal to one on $[-2,2]^2$, using the
convention $\widehat\phi(\lambda)=\int e^{-i\lambda\cdot z}\phi(z)\,\dd z$.
Put $\phi_h(z)=h^2\phi(hz)$. Then $F_j=F_j*\phi_{h_j}$, as is seen by
expanding each polynomial in the convolution. Derivatives of positive
order of $\widehat\phi_{h_j}$ vanish at every frequency involved.

For $|\alpha|=4$ and $|z|\le R$, differentiating the kernel and
estimating the vector norm inside the integral gives, with $h=h_j$,
\[
 \|\partial^\alpha F_j(z)\|
 \le C h^4\int_{\R^2}(1+R+|w|/h)^3
       |\partial^\alpha\phi(w)|\,\dd w
 \le C_R(h^4+h).
\]
Taylor's formula along the segment from zero to $z$ now gives
\[
 \sup_{|z|\le R}\|F_j(z)-T_j(z)\|=O_R(h_j),
\]
where $T_j$ is the cubic Taylor polynomial at zero.

Write $T_j(z)=\sum_{|\alpha|\le3}c_{j,\alpha}z^\alpha$. Evaluation on
the ten nonnegative integer pairs $(a,b)$ with $a+b\le3$ is invertible
on scalar cubics. Indeed, the rows $b=0,1,2,3$ successively force a
polynomial vanishing there to be divisible by $v,v-1,v-2,v-3$ in its
second variable $v$. The inverse evaluation matrix bounds each
$\|c_{j,\alpha}\|$ by a fixed multiple of the largest norm at these
points. Hence the real Gram matrices
$(\operatorname{Re}\ip{c_{j,\alpha}}{c_{j,\beta}})_{\alpha,\beta}$
have a subsequence converging to a positive semidefinite matrix $K$.
Along this subsequence, with $m(z)$ the vector of the ten monomials,
we obtain
$p(z)=\lim_j\|T_j(z)\|^2=m(z)^{\mathsf T}Km(z)$.
Factoring $K$ proves the claim.
\end{proof}

\subsection*{Application to the two-angle test}
Suppose along a sequence $t\downarrow0$ that $k\sqrt t\to0$ and
$g_k(t)/t^3$ is bounded. Pass to a subsequence on which the latter
ratio tends to $c_0$ and $k\sqrt t$ decreases to zero. Write
$r=\sqrt t$, $z=(u,v)$, $x=ru$, $y=rv$. Use the vector from
\cite[Eq.~(8)]{Chaturvedi},
\[
 \psi=(1,b,c,d)^{\mathsf T},\qquad b=x^2y/12,\quad c=xy^2/12,\quad
 d=-xy/4.
\]
For the squares in \eqref{eq:cert} set
$F_r(z)=r^{-3}(\pi_{x,y}(p_i)\psi)_i$. Then
\begin{equation}\label{eq:limitgap}
 \|F_r(z)\|^2=r^{-6}\bigl(g_k(t)\|\psi\|^2+E(r,x,y)\bigr),\qquad
 E(r,x,y)=\ip{\psi}{M_{r^2}(x,y)\psi}.
\end{equation}
Put $R=|r|+|x|+|y|$. In \eqref{eq:compress} the choice $d=-xy/4$
gives $s_xs_y+c_xc_y d=O(R^4)$. Hence the contribution from
coordinates $00,11$ is
\[
 -\frac{r^2x^2y^2}{4}+\frac{x^2y^2(x^2+y^2)}{16}+O(R^8).
\]
The $01,10$ block of \eqref{eq:matrix} is $6I+O(R^2)$. On these two
coordinates the image of $(1,0,0,d)^{\mathsf T}$ under $M_{r^2}(x,y)$ is
\[
 -\tfrac12(x^2y,xy^2)^{\mathsf T}+O(R^5)
 =-6(b,c)^{\mathsf T}+O(R^5).
\]
Thus the remaining contribution is $-6(b^2+c^2)+O(R^8)$. Since
$1/16-1/24=1/48$, we get
\[
 E=-\frac{r^2x^2y^2}{4}+\frac{x^4y^2+x^2y^4}{48}+O(R^8).
\]
By \eqref{eq:limitgap}, locally uniformly in $(u,v)$,
\[
 \|F_r(u,v)\|^2\longrightarrow
 p(u,v)=c_0+\frac{u^4v^2+u^2v^4}{48}-\frac{u^2v^2}{4}.
\]

Each letter contributes at most one frequency step $r$ in one
coordinate. The frequencies lie in $[-kr,kr]^2$ and the polynomial
factors have degree at most three. For $r|z|\le1$, Taylor's theorem
on a compact set gives $|E|\le C r^6(1+|z|)^6$ and $\|\psi\|=O(1)$.
For $r|z|\ge1$, the matrix $M_{r^2}$ is uniformly bounded and
$\|\psi\|=O((r|z|)^3)$. Thus $\|F_r(z)\|\le C'(1+|z|)^3$ in both
regions by \eqref{eq:limitgap}, with constants independent of $k$.

After rescaling, the limit is a constant plus a multiple of the
Motzkin polynomial,
\[
 p(2u,2v)=c_0-\tfrac43+\tfrac43
 (1+u^4v^2+u^2v^4-3u^2v^2).
\]
See also \cite[Theorem~8]{Phase} for the corresponding eigenvalue
limit. Lemma~\ref{lem:limit} would express $p$ as a sum of squares of
real cubics. We conclude as in \cite[after Eq.~(16)]{Chaturvedi}.
Since $p$ is constant on each axis, every summand before
squaring is bounded there and hence constant there. Its only possible
monomials are $1,uv,u^2v,uv^2$. The coefficient of $u^2v^2$ in its
square is therefore nonnegative, in contradiction to $-1/4$ in $p$.

The connection with Section~\ref{sec:lower} is visible on the diagonal.
Here the limit is $p(u,u)=c_0-u^4/4+u^6/24$. For the test vector
$\xi$ in \eqref{eq:diagonal}, the same scaling $x=ru$ gives instead
$c_0-u^4/4+u^6/8$ after division by $r^6$. The simpler vector preserves
the negative quartic term and gives an exact trigonometric identity.
In the limiting argument the axes exclude linear terms in each
factor. At finite level they give the derivative bound \eqref{eq:axes}.

\end{document}